\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz,booktabs}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperTitle}{Tensor Rank along the Invariant Flag of Two-Row Specht Modules}
\newcommand{\VersionDate}{31 December 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries Tensor Rank along the Invariant Flag\\of Two-Row Specht Modules}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace \VersionDate}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}

\newcommand{\arank}{\widetilde R}
\newcommand{\srank}{R_{\mathrm{sym}}}
\newcommand{\MM}{\mathrm{MM}}
\newcommand{\spm}{\phi_{\mathrm{M}}}
\newcommand{\spt}{\phi_{\triangle}}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\bs}{\boxtimes}
\newcommand{\fl}[1]{\lfloor #1\rfloor}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\low}[2]{#1^{\underline{#2}}}
\newcommand{\code}[1]{\texttt{#1}}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
Every nonzero invariant trilinear form on the complex Specht module
$[N-t,t]$ has all three flattening ranks equal to the dimension $d$.
We determine when the ratio of tensor rank to $d$ stays bounded and
when it tends to infinity. For $1\le t\le N/3$, let $J$ be the last
nonzero index in an invariant basis defined by set intersections.
With $L=J\log_2(N/t)$, we bound the logarithm of the ratio between
$5L/72-O(1)$ and $L+1$, uniformly in the coefficients.
The same bounds hold for asymptotic and symmetric rank.
The lower bound holds simultaneously for all such forms at any
spectral point assigning at least $2^{9/4}$ to two-by-two matrix
multiplication. Opposite harmonic corrections preserve a full
partition tensor at the endpoint $N=3t$. A separate balanced partition
estimate gives the sharp exponent there for even $t$ and $J=t/2$.
We also give a uniform comparison up to $t/N=17/50$, after eliminating
dependent coordinates.
\end{abstract}

\section{A rank question invisible to flattenings}\label{sec:intro}

On an irreducible representation of the symmetric group, contraction
of a nonzero invariant trilinear form in any one argument is injective.
Each one-leg flattening therefore has rank equal to the dimension of
the representation. Even with the shape fixed at each size, the tensor
ranks can differ by an exponential factor. Which sequences of forms
escape every constant multiple of the flattening bound?

Let $M_{N,t}$ be the complex vector space of functions on the $t$-subsets
of $[N]=\{1,\ldots,N\}$. We use the harmonic model
\[
 H_{N,t}=\ker D_t,\qquad (D_t x)_S=\sum_{i\notin S}x_{S\cup\{i\}}
 \quad (|S|=t-1),\qquad H_{N,0}=\C .
\]
For $2t\le N$ this is the Specht module $[N-t,t]$, of dimension
$d(N,t)=\binom Nt-\binom N{t-1}$, with out-of-range binomials zero.
For $0\le j\le\fl{t/2}$ define
\begin{equation}\label{eq:F}
 F_j^{N,t}(x,y,z)=
 \sum_{\substack{|Z|=t-2j,\ |A|=|B|=|C|=j\\
                 Z,A,B,C\ \mathrm{pairwise\ disjoint}}}
 x_{Z\cup A\cup B}\,y_{Z\cup B\cup C}\,z_{Z\cup C\cup A}.
\end{equation}
The inputs lie in $H_{N,t}$. Exactly $j$ points occur in each specified
pair of sets alone. Another $t-2j$ occur in all three. We often omit the
superscript. For $3t\le N$ the initial spans of the $F_j$ form a complete
flag in the space of trilinear forms invariant under the simultaneous
action of $S_N$ (Proposition~\ref{prop:flag}). In particular,
every nonzero invariant has a unique expansion
\begin{equation}\label{eq:T}
 T=\sum_{j=0}^J c_j F_j,\qquad c_j\in\C,\qquad
 c_J\ne0,\qquad 0\le J\le\fl{t/2}.
\end{equation}
All logarithms are binary except for $\ln$. Write $R$ for tensor rank,
the minimum length of a sum of products of three linear forms, and
$\srank$ for the minimum length when each product must be a cube.
Write $\bs$ for tensor product with corresponding legs grouped together,
and $\arank(T)=\inf_{k\ge1}R(T^{\bs k})^{1/k}$ for asymptotic rank.
Equivalently one may take the limit, by submultiplicativity.

\begin{theorem}\label{thm:main}
There is an absolute constant $C$ such that for every normalized spectral
point $\spm$ over $\C$ with $\spm(\MM_2)\ge2^{9/4}$, every $1\le t\le N/3$
and every $T$ in \eqref{eq:T}, writing $d=d(N,t)$ and $L=J\log(N/t)$,
\begin{equation}\label{eq:main}
 \frac{5L}{72}-C
 \ \le\ \log\frac{\spm(T)}d
 \ \le\ \log\frac{\arank(T)}d
 \ \le\ \log\frac{R(T)}d
 \ \le\ \log\frac{\srank(T)}d
 \ \le\ L+1.
\end{equation}
Each one-leg flattening has rank $d$.
\end{theorem}

Here $\MM_q$ denotes matrix multiplication of order $q$.
Section~\ref{sec:prices} explains spectral points and the
matrix multiplication lower bound used to ensure existence of
such a point. Along any sequence in the theorem, each of the three
rank ratios is bounded exactly when $L$ is bounded, and tends to
infinity exactly when $L$ does. The same point may be used for all
sizes, which also gives a bound for products of different forms
(Corollary~\ref{cor:mixed}).

For a separate effective estimate, Appendix~\ref{sec:effective} gives
$\log(\spm(T)/d)\ge L/17-1000$ for the same point.
The coefficients can vary freely with the sizes. At density close to
$1/3$, an error of order $\log N$ in the lower bound would already
obscure what happens at $J=\fl{\log\log N}$. A bound only on the
limiting exponential rate in $N$ would miss every $J=o(N)$ at positive
density. We will keep the cost of the common part to within a bounded
additive error in the logarithm.

The two ends of the flag are particularly simple. Write $h$ for binary
entropy. At $N=6J$, $t=2J$ the first coordinate $F_0$ has logarithmic
rank $Nh(1/3)+O(\log N)$. Every combination with $c_J\ne0$ has
logarithmic rank $N-O(\sqrt{N\log N})$, using an additional estimate
for balanced partitions (Theorem~\ref{thm:sharp}). This sharper
estimate also enters the extension to $t/N\le17/50$ in
Theorem~\ref{thm:extended}, where we first shorten the flag.
We make no claim that $J$ determines the rank exponent in general.

\paragraph{Context.}
Kaski and Micha{\l}ek~\cite[Definition~36 and Corollary~38]{KM}
characterize a worst-case exponent by maximizing ordinary rank over
invariant Specht tensors with a fixed bound on the number of rows.
We fix three equal two-row shapes at each size and compare each form
with its own flattening rank. The dimension of the invariant space
is the equal-shape case of the two-row Kronecker coefficient formula
of Rosas~\cite[Corollary~5]{Rosas}. We give a direct proof using
completion sums and complementary subsets.

For $t=2$ write $X_{ij}=x_{\{i,j\}}$ for $i\ne j$ and $X_{ii}=0$.
The completion equations are exactly the zero row sums of this
symmetric matrix. The cyclic sum $\operatorname{tr}(XYZ)$ gives $F_1$, and
$\sum_{\alpha\ne\beta}X_{\alpha\beta}Y_{\alpha\beta}Z_{\alpha\beta}$
gives $2F_0$. Both contractions occur in the replicon interaction of
Pimentel, Temesv\'ari and De~Dominicis~\cite[Eqs.~(26) and~(38)]{PTD}.
Chiantini et al.~\cite[Theorem~1.1]{CHI} relate trace cubics on
several matrix spaces to the matrix multiplication exponent. Here a lower bound must hold on the subspace
with zero row sums and survive arbitrary changes in the lower
coefficients of \eqref{eq:T}.

The author's earlier drafts study the sparse regime and give a uniform
comparison up to $t/N=7/32$. A separate fixed-density analysis allows
an $o(N)$ error in the logarithm. Such an error can absorb the entire
gain when $J=o(N)$. We use a block selection idea from the author's
notes on uniform rank excess. Our aim here is a bounded additive error
throughout the stable range at one common spectral point. The coefficient
$5/72$ is a sufficient constant for this purpose.

\paragraph{Outline.}
We isolate the last coefficient on part of the ground set and keep a
constant fraction of the diagonal on the rest. On the first part, a
sender distributes points to two receivers. Harmonic corrections move
sender points to the right and receiver points to the left. Equality of
the counts on every prefix rules out all these moves. The choice of
which blocks to occupy contributes to the rank, even when some blocks
are vacant. We compare the two parts before taking limits.
The sharp endpoint estimate has a separate proof, based on two
operators whose exact expressive power we determine.

\section{The flag and its upper bound}\label{sec:flag}

Put $U_j=D_{j+1}^{\mathsf T}$ and omit degree indices when convenient.
All these operators have real matrices in the subset bases.

\begin{lemma}\label{lem:commute}
On $M_{n,k}$ one has $DU-UD=(n-2k)I$, interpreting $UD=0$
at $k=0$. For $k<n/2$ the map $U_k$ is injective.
\end{lemma}
\begin{proof}
The diagonal multiplicities in $DU$ and $UD$ are $n-k$ and $k$.
Off the diagonal both count the same exchange of two points.
Taking the Hermitian inner product with the input gives
$\|Ux\|^2=\|Dx\|^2+(n-2k)\|x\|^2$.
\end{proof}

It follows that $D_t$ is onto for $1\le t\le n/2$, giving $d(n,t)$.
The usual identification of this kernel by Young's rule
(see \cite[\S9.1]{FM}) also follows from the orbit argument below.
Products of harmonic functions on disjoint sets define harmonic functions
at the sum of their degrees by extension by zero outside the prescribed
sizes. Every completion sum is zero or reduces to one local completion sum.

The completion equations also give the following form of irreducibility.

\begin{lemma}\label{lem:orbit}
The orbit of any nonzero $x\in H_{N,t}$ spans $H_{N,t}$.
\end{lemma}
\begin{proof}
Fix a $t$-set $A$. Among harmonic vectors fixed by the stabilizer
of $A$, the coordinate at $A$ determines the entire vector.
Indeed, suppose that coordinate is zero and argue by induction on
$|S\setminus A|$ for another $t$-set $S$. Delete $i\in S\setminus A$
and take the completion sum. Completions inside $A$ vanish by induction.
All other completions have the value at $S$ by transpositions outside
$A$, and at least one such completion exists. Hence this value is zero.

If the orbit span were proper, its annihilator would contain a
nonzero vector $y\in H_{N,t}$ for the bilinear dot product. This
pairing is nondegenerate since complex conjugation preserves the
completion equations. Every translate of $y$ annihilates every
translate of $x$. Choose $A$ with $x_A\ne0$ and translate $y$ to
make $y_A\ne0$. Sum each vector over the stabilizer of $A$, obtaining
$X,Y$ with $X_A,Y_A\ne0$ and $X\cdot Y=0$. Now $\overline{Y}$ is
fixed as well and thus a multiple of $X$. This contradicts
$\overline{Y}\cdot Y>0$.
\end{proof}

\paragraph{Identification with the Specht module.}
Identify a tabloid with its bottom row, a $t$-set. In a tableau of
shape $(N-t,t)$ write $a_i,b_i$ for the bottom and top entries in the
$i$th two-box column. The polytabloid has coefficient
\[
 \prod_{i=1}^t(\mathbf 1_{a_i\in S}-\mathbf 1_{b_i\in S})
\]
at a $t$-set $S$. Indeed the column alternation chooses one entry
in each pair, with a minus sign for each swap. Every $(t-1)$-set misses
a pair. Only the two completions in that pair can contribute, and
they cancel. The polytabloid is therefore harmonic, and its coefficient
at the original bottom row is one. Since the Specht module is the
span of the polytabloids, Lemma~\ref{lem:orbit} gives equality with
$H_{N,t}$ for $2t\le N$, including the empty product when $t=0$.

\paragraph{Spanning by intersection forms.}
We first show that the full list in \eqref{eq:F} spans the invariant
space at every size. Extend an invariant form to the permutation module
by any linear retraction onto $H_{N,t}$ in each argument. Expand in
coordinates and average over simultaneous permutations. On restriction
to $H_{N,t}$ this recovers the original form, so it suffices to consider
the orbit sums
\[
 W(A,B,C)=\sum_{\sigma\in S_N} x_{\sigma A}y_{\sigma B}z_{\sigma C}.
\]
Suppose $i\in A\setminus(B\cup C)$ and put $A'=A\setminus\{i\}$.
The completion sum gives
$\sum_{j\notin A'}W(A'\cup\{j\},B,C)=0$.
Each $j$ outside $A'\cup B\cup C$ gives the original summand by
transposing $i,j$. There is at least one such $j$. Every other
summand has a strictly smaller union. The same argument applies to
the other two sets.

Induction leaves triples with no point in just one set. The three
pair-only regions then have equal size $j$ and the common region
has size $t-2j$. Any two quadruples of disjoint regions with those
sizes are related by a permutation, by matching the regions separately.
Thus each surviving orbit sum is a multiple of $F_j$.

\begin{proposition}\label{prop:flag}
When $3t\le N$, the forms $F_j$ in \eqref{eq:F} form a basis of all
invariant trilinear forms. Their span through $J$ equals the span of
$G_t,\ldots,G_{t+J}$, where
\[
 G_s=\sum_{|S|=s}\ell_S^{\otimes3},\qquad
 \ell_S(x)=\sum_{\substack{A\subseteq S\\|A|=t}}x_A .
\]
Each nonzero invariant form has all flattening ranks $d(N,t)$.
\end{proposition}
\begin{proof}
For $t=0$ the assertions are immediate. To see independence for $t>0$,
take the largest index $J$ in a putative relation with a nonzero coefficient.
For each of the three pairs reserve $J$ disjoint two-point sets. On each
one put the vector $(1,-1)$ in the two indicated legs. Reserve a further
$t-2J$ disjoint triples and put $(1,1,-2)$ in all legs on each triple.
These use $3t$ points. Take products. On each two-point set a surviving
term must use the same point twice, and on each triple it must use the
same point three times. Thus only $F_J$ contributes and its value is
$2^{3J}(-6)^{t-2J}$. Together with spanning, this gives dimension
$\fl{t/2}+1$ and proves the basis assertion. The kernel of contraction
in each leg is invariant and proper, hence zero by Lemma~\ref{lem:orbit}.

For $x\in H_{N,t}$ set $P_x(X)=\sum_A x_A\prod_{i\in A}X_i$.
Since $\sum_i\partial_iP_x=0$, translating all variables by the same
scalar leaves $P_x$ fixed. Evaluate the three polynomials on the same
independent Bernoulli coordinates of mean $p$ and center the coordinates.
The first three centered moments are $0$, $p(1-p)$ and
$p(1-p)(1-2p)$. Substituting $p=u/(1+u)$ and clearing denominators gives
\begin{equation}\label{eq:Bernoulli}
 \sum_s G_s u^s =
 u^t(1+u)^{N-3t}\sum_j u^j(1-u)^{t-2j}F_j .
\end{equation}
In degrees $t$ through $t+J$ the change of basis is unit triangular.
\end{proof}

\begin{lemma}\label{lem:upper}
Every $T$ as in Theorem~\ref{thm:main} satisfies
$d\le\arank(T)\le R(T)\le\srank(T)\le 2d(N/t)^J$.
\end{lemma}
\begin{proof}
Flattening the first leg at basis vectors gives $d$ independent rows.
Their $k$-fold products are independent on tuples of pure inputs,
by applying independence one slot at a time. A decomposition of
$T^{\bs k}$ into $n$ summands puts these rows in the span of $n$
functions on the last two legs. Thus $d^k\le n$.
The intermediate comparisons follow from the rank definitions.
Proposition~\ref{prop:flag} gives $\srank(T)\le S_J=\sum_{i=0}^J\binom N{t+i}$
since scalars have cube roots. The next summand is at most
$(N/t-1)\binom N{t+J}$, so $S_{J+1}\le (N/t)S_J$. Finally
$S_0=\binom Nt\le 2d$ since $t/(N-t+1)\le1/2$.
\end{proof}

\section{Spectral inputs and shared labels}\label{sec:prices}

Write $X\preceq Y$ if $X$ is obtained from $Y$ by a linear map on each
leg. A spectral point $\phi$ is nonnegative, normalized to one on the
unit tensor, monotone for $\preceq$, additive on direct sums and
multiplicative for $\bs$. In particular it takes the value $q$ on the
diagonal of length $q$. It is subadditive on ordinary sums by restriction
from a direct sum. Strassen's duality gives
$\arank(X)=\max_\phi\phi(X)$
\cite[Theorem~1.1 and Proposition~1.6]{CVZ}.

We will also use monotonicity for degeneration by polynomial maps.
If a tensor-valued polynomial of degree at most $D$ has constant term
$X$ and is a restriction of $Y$ for every nonzero parameter, polynomial
interpolation after taking the $k$th power gives
$\phi(X)^k\le(kD+1)\phi(Y)^k$. Taking roots proves the claim.
Laurent monomials in the maps are allowed when the resulting tensor
is polynomial.

\paragraph{Matrix multiplication input.}
Let $\MM_q$ denote the trace product $\operatorname{tr}(XYZ)$ on
$q$-by-$q$ matrices. We use $\arank(\MM_2)\ge 2^{9/4}$ over $\C$,
the lower direction of \cite[Corollary~1.2]{MM}. To see the
connection with the circuit exponent, index rows and columns by
binary words of length $k$. Then $\MM_2^{\bs k}$ is $\MM_{2^k}$
with the third edge transposed to read the output position. A
decomposition of length less than $(2^k)^{9/4}$ for any $k\ge1$
would give an exponent strictly below $9/4$ by recursive block
multiplication. Duality supplies
a point with $\spm(\MM_2)\ge2^{9/4}$. Fix any such point and put
$\omega_{\spm}=\log\spm(\MM_2)$. Since $\MM_u\bs\MM_v=\MM_{uv}$
up to reindexing and smaller matrices embed in larger ones, sandwiching
$q^k$ between consecutive powers of two and taking $k$th roots gives
\begin{equation}\label{eq:pairs}
 \spm(\MM_q)=q^{\omega_{\spm}}\ge q^{9/4}.
\end{equation}
Equivalently, $\MM_q$ is a product of three identity pairings of
length $q$, one on each pair of legs. Write $E_{BC}(q)$ for the
pairing on $B,C$ with a scalar leg at $A$.

\paragraph{Additional input for the sharp endpoint and the extension.}
Let $B_m$ be the sum over all ordered partitions of $[3m]$ into
three $m$-sets, with coefficient $+1$ on each partition.
We use a second point $\spt$ with
\begin{equation}\label{eq:liu}
 \log\spt(B_m)\ge 3m-6\log(m+1)\qquad(m\ge1).
\end{equation}
To see the common quantifier, fix the planar price system of
Liu~\cite[\S2 and opening of \S3]{Liu} over $\C$ and the three sites $e$ of a regular
triangle on the unit circle. Their half-perimeter is $w=3\sin(\pi/3)$.
For this fixed set of sites, $H(X;e)/w$ in Liu's notation is the
logarithm of a single normalized spectral point. Use the price
inequality in \cite[Theorem~3.2 and end of its proof]{Liu} with $r=3$, $b=m$ and the
unsigned choice $c_+=0$. Division by $w$ gives
$3(m-\log\binom{m+2}{2})$ as a lower bound. Since
$\binom{m+2}{2}\le(m+1)^2$, this proves \eqref{eq:liu}
for the same point at every $m$. The numerical bound on asymptotic
rank alone would allow the point to vary. We do not identify $\spt$
with $\spm$.

Here is a useful way to obtain the same bound from a cyclically
invariant point. Let $E$ be the array on three bits supported, with
value one, at $100,010,001$. Suppose that cyclic permutation of the
legs preserves $\spt$ and that $\spt(E)\ge2$. The full array of ordered
partitions of $m$ elements then has value at least $2^m$, by taking
$m$ copies of $E$. Split this array by the three Hamming weights $(a,b,c)$ with $a+b+c=m$. By subadditivity one
of the $\binom{m+2}2$ parts has value at least
$2^m/\binom{m+2}2$. This part is a restriction of the partition array on
$m$ elements with part sizes $a,b,c$. Take its product with the two
cyclic permutations. This is a restriction of $B_m$ to prescribed
part sizes on three successive blocks of $m$ elements. Thus
$\spt(B_m)\ge(2^m/\binom{m+2}2)^3$, as required. Appendix~\ref{sec:sites}
constructs such a point from a spectral plane.

We recall the finite separation lemma of
OpenAI~\cite[Proposition~3.1]{Finite}. We give its Fourier proof to
track which labels each leg can use in the three simultaneous
applications in Section~\ref{subsec:assignments}.

\begin{lemma}[A label on two legs]\label{lem:labels}
Let $M\ge1$ and $Y=\sum_{i=0}^{M-1}Y_i$, where
$Y_i\in A\otimes B_i\otimes C_i$ and the last two spaces are
$B=\bigoplus_i B_i$ and $C=\bigoplus_i C_i$.
Then a direct sum of $5M$ copies
of $Y$ degenerates to
$\bigoplus_{i=0}^{M-1} (Y_i\bs E_{BC}(M))$.
\end{lemma}
\begin{proof}
Take $5M$ copies in direct sum, indexed by $u\bmod 5M$, and let $\zeta$
be a primitive $5M$th root of unity. Retain $i$ on $B,C$ and add
indices $x,y,g\in\{0,\ldots,M-1\}$ on $B,C,A$, respectively.
Sum out the copy
index with local coefficients
\[
 \zeta^{u(x-i)}v^{ix-i^2},\qquad
 \zeta^{u(-y-i)}v^{-iy},\qquad
 \zeta^{2ug}v^{g^2}.
\]
The third map is independent of $i$. Orthogonality forces
$x-y+2(g-i)=0$, since the absolute value is less than $5M$.
The exponent of $v$ is now $(g-i)^2$. Thus the constant term is $5M$
times the direct sum of $Y_i\bs E_{BC}(M)$, with $g=i$ and $x=y$.
Divide one map by $5M$ to remove the scalar. In particular,
$A$ now has a local copy $g$ of the shared label.
\end{proof}

\section{A restriction that isolates the last coordinate}\label{sec:blocks}

We first build an active part of degree $2J$ in each leg. The aim is
to preserve only configurations with $J$ points per pair. We will
measure the number of independent indices that survive per ground point.
Write $h(a)=-a\log a-(1-a)\log(1-a)$ with $0\log0=0$.

For the block construction take $0<\gamma\le1/3$, an integer $b\ge3$
and an occupied fraction $\kappa$. We use $\kappa=1$, except that
$b=3$ uses $\kappa=49/50$. Require
\begin{equation}\label{eq:tilt}
 C_b(X)=(1+X)^b-1,\qquad
 1<3\gamma b/2,\qquad \mu=\frac{3\gamma b}{2\kappa},\qquad x C_b'(x)/C_b(x)=\mu .
\end{equation}
The last expression is the mean of the distribution on $1,\ldots,b$
with probabilities $\binom bi x^i/C_b(x)$. Its derivative in $\ln x$
is the positive variance. The mean starts at $1$ in the limit and
exceeds $b/2$ at $x=1$. For $b=3$ it reaches $12/7$ there, whereas
$\mu\le75/49$. Thus a unique $0<x<1$ exists in all cases.
Set
\begin{equation}\label{eq:rate}
 \Lcal_b(\gamma)=\frac{h(\kappa)+3h(\kappa/2)
      +3\kappa(\log C_b(x)-\mu\log x)}{4b},\qquad
 \Lcal_0(\gamma)=\frac34 h(3\gamma/2).
\end{equation}

\begin{proposition}\label{prop:active}
Fix $b,\gamma$ as in \eqref{eq:tilt}, or $b=0$ and $0<\gamma<1/9$.
As $J\to\infty$ there are $n_1=2J/\gamma+o(J)$ points and a triple
of linear maps into $H_{n_1,2J}$, one per leg, giving the following
restriction simultaneously for $0\le i\le J$.
\begin{equation}\label{eq:active}
 F_i^{n_1,2J}\mapsto0\ (i<J),\quad F_J^{n_1,2J}\mapsto Y,\qquad
 \log\spm(Y)\ge(2J/\gamma)\Lcal_b(\gamma)-o(J).
\end{equation}
The error is independent of $\spm$. At $\gamma=1/3$ one may take
$n_1=6J$ exactly.
\end{proposition}

For $b=0$ use three disjoint sets of $u=\fl{2J/(3\gamma)}$ points,
one per pair. In each use degree $J$ in the two indicated legs.
Surviving points must be paired, leaving the product of three dot
products on $H_{u,J}$. This pairing is nondegenerate by the real
model. By \eqref{eq:pairs} the value is $d(u,J)^{\omega_{\spm}}$, and
$\log d(u,J)=u h(J/u)+o(u)$ by Stirling's formula. This gives
\eqref{eq:active}. To obtain the other rates we will also exploit
the freedom to choose the blocks used by each pair.

\subsection{Opposite harmonic corrections}

For $4r\le n$ define the trilinear form on unrestricted subset arrays
\[
 Q^A_{n,r}(x,y,z)=
 \sum_{\substack{|B|=|C|=r\\B\cap C=\varnothing}}x_{B\cup C}\,y_B\,z_C.
\]
The first leg, called the sender, holds the union. Complementing it
gives the partition tensor with parts $(n-2r,r,r)$. Define $Q^B,Q^C$
by cycling the roles of the legs and put
$\mathcal Q_{n,r}=Q^A_{n,r}\bs Q^B_{n,r}\bs Q^C_{n,r}$.

\begin{proposition}\label{prop:bidir}
For $r,K\ge1$ and $4r\le n$, put
\begin{equation}\label{eq:bidir}
 N_*=3Kn+24r,\qquad J_*=2r(K+2),\qquad t_*=2J_* .
\end{equation}
One triple of local maps sends $F_{J_*}^{N_*,t_*}$ to
$\mathcal Q_{n,r}^{\bs K}$ and every $F_i^{N_*,t_*}$ with $i<J_*$
to zero. In particular $N_*-6J_*=3K(n-4r)$.
\end{proposition}

We give the maps first. Let $y$ be harmonic of degree $v$ on $m$ points.
Write $p=m-2v$ and let $f$ be a homogeneous subset array on a disjoint
set with $D^{s+1}f=0$, $s\le p$. Then
\begin{equation}\label{eq:correction}
 C_s(f,y)=\sum_{j=0}^s\frac{(-1)^j}{j!\,\low p j}D^jf\otimes U^jy,
 \qquad \low p j=\prod_{i=0}^{j-1}(p-i)
\end{equation}
is harmonic. Indeed $DU^j y=j(p-j+1)U^{j-1}y$ by
Lemma~\ref{lem:commute}, so successive terms cancel under $D$.
A positive $j$ moves $j$ points from the region of $f$ to that of $y$.

Set $H=2r$. In the region with sender $A$ put $H$ triples at the head,
followed by $K$ layers of $n$ points and a tail of $H$ points.
On each head triple take $w=(1,1,-2)$ at both receivers and $Uw$
at the sender. Since $DUw=w$ and $Dw=0$, each sender
input on a head triple is killed by $D^2$.
For the sender, start with the empty-set vector on the tail and attach
the layers in reverse order, taking an arbitrary degree-$2r$ array for
$f$ and using \eqref{eq:correction} with $s=2r$ each time.
After $q$ layers the available $p$ is $H+q(n-4r)\ge H$,
so attach the head triples one by one in reverse order with $s=1$.
Each attachment reduces $p$ by one.
For each receiver, start with the head and attach the layers in
forward order with arbitrary degree-$r$ arrays. Now
$p=H+q(n-2r)\ge r$ suffices for $s=r$. Neither receiver uses the tail.
These prescriptions on products extend linearly to the full local spaces.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \foreach \x/\name in {0/Head,2.7/Layer 1,5.4/Layer 2,8.1/Layer 3,10.8/Tail}{
   \draw[ink,rounded corners=2pt] (\x,0) rectangle +(2.1,.74);
   \node at (\x+1.05,.37) {\name};
 }
 \draw[ink,->,thick] (1.05,1.03) -- node[above] {Sender corrections} (11.85,1.03);
 \draw[->,thick] (9.15,-.27) -- node[below] {Receiver corrections} (1.05,-.27);
 \draw[dashed] (5.1,-.27) -- (5.1,1.03);
\end{tikzpicture}
\caption{A cut after layer 1. Any correction crossing it decreases
the sender count on the left or increases the total receiver count
there. A contributing term requires equality at every cut.}
\label{fig:sender}
\end{figure}

\begin{lemma}\label{lem:last}
In a contributing term every correction index is zero.
\end{lemma}
\begin{proof}
In this entire region the sender degree $2H+2Kr$ equals the sum of
the receiver degrees. Each sender point must occur on a receiver by
\eqref{eq:F}. Thus the receiver sets are disjoint and their union is
the sender set. Thus the counts agree on every prefix, counting the
head triples separately. They agree before correction too. As in
Figure~\ref{fig:sender}, each cut can only lose sender points and gain
receiver points on its left. Every positive correction crosses a cut
and breaks equality there.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:bidir}]
Each head triple contributes
$\sum_{i\ne j}(w_i+w_j)w_i w_j=-2\sum_i w_i^3=12$.
By Lemma~\ref{lem:last} each middle layer contributes exactly $Q^A_{n,r}$.
Use three disjoint regions with cyclically chosen senders and multiply
the inputs within each leg. No point occurs in all three sets and
each pair uses $2H+2Kr=J_*$ points. Dividing by $12^{3H}$ on one leg
proves the simultaneous assertion.
\end{proof}

\subsection{Choosing the occupied blocks}\label{subsec:assignments}

Divide a layer into $p$ blocks of size $b$, so $n=pb$, and put
$\ell=\kappa p/2$, always an integer here. The two receivers use $\ell$
blocks each and the sender uses $2\ell$. Recording the blocks met by
each set leaves labels
\[
 I=V\sqcup W,\qquad |V|=|W|=\ell,\qquad
 v_A=\binom p{2\ell},\qquad v_B=v_C=\binom p\ell .
\]
The numbers $v_A,v_B,v_C$ count labels available at the three legs.
When $2\ell=p$ all receiver labels are paired by complementation.
Allowing vacant blocks gives more choices at the sender. To exploit
these we keep many pairs of labels per sender, while making every
receiver label determine its entire triple. A related spectral use of
the laser method is given in \cite[\S\S4--5, Lemma~5.1]{Singh}.

\begin{lemma}\label{lem:vacant}
For $2\ell\le p\le3\ell$ one can retain an induced family of triples
with $P$ sender labels, $Q$ triples per retained sender, and just one
triple per retained receiver label, where
\begin{equation}\label{eq:vacant}
 \log P\ge\log v_A-o(p),\qquad
 \log Q\ge\log(v_B/v_A)-o(p).
\end{equation}
\end{lemma}
\begin{proof}
Write $d_0=\binom{p-\ell}\ell$, $D_0=\binom{2\ell}\ell$. There are
$v_B d_0=v_A D_0$ edges, with $d_0\le D_0$.
Choose $S\subset\{0,\ldots,d_0-1\}$ with no nonconstant three-term
arithmetic progression and $|S|/d_0=2^{-o(p)}$. For completeness, when
$d_0$ grows, take $k=\fl{\sqrt{\log d_0}}$ and
$a=\fl{d_0^{1/k}/2}$. Among $k$-digit strings in base $2a$ with digits
less than $a$, keep the largest class of constant sum of squares.
There are at least $a^k/(1+ka^2)$ such strings. A midpoint relation
has no carries, and strict convexity forces equality. This gives the
claimed size since $\log d_0\le p$. Bounded $d_0$ needs just a singleton.

Work modulo $q=12d_0$. Choose independent uniform $u,v,w_1,\ldots,w_p$.
With $w(X)=\sum_{i\in X}w_i$, retain vertices for which
\[
 u+w(I)\in S,\qquad v-w(V)\in S,\qquad u+v+w(W)\in2S
\]
on the respective legs, where $2S=\{2s:s\in S\}$. On an edge the first
two residues sum to the third. There is no wraparound on $S+S$, so
survival is equivalent to equality of the first two residues in $S$.
This has probability $|S|/q^2$, leaving $w$ uniform even conditionally.
For a second edge sharing any one label, survival forces equality of
the $w$-sums of two distinct sets on another leg. Indeed the shared
label determines the common residue. Conditioning on all but one
coordinate of the symmetric difference bounds this probability by $1/q$.

For a surviving edge let $n_A,n_B,n_C$ count other surviving edges
at its vertices. The conditional expectation of
$D_0(n_B+n_C)+d_0 n_A$ is at most $3d_0 D_0/q=D_0/4$.
Keep the edges with this quantity at most $D_0/2$. For some choice
of residues at least $H_0=v_B |S|/(288d_0)$ edges remain. Their receiver
degrees were already one before this last deletion. Consequently every
further subset of these edges is induced on its incident vertices.
The sender degrees are at most $1+D_0/(2d_0)\le2D_0/d_0$.

If the actual number retained is $H'\ge H_0$, discard senders of degree
less than $Q=\fl{H'/(2v_A)}+1$. At least $H'/2$ edges remain. Trim
each surviving sender to $Q$ edges. Then $P\ge v_A|S|/(1152d_0)$
and $Q\ge v_B|S|/(576d_0v_A)$, as required.
\end{proof}

\begin{lemma}\label{lem:dimension}
Take $r=\fl{\mu\ell}$ and put $D=[X^r]C_b(X)^\ell$. Then
\begin{equation}\label{eq:dimension}
 \log D=\ell(\log C_b(x)-\mu\log x)+o(\ell).
\end{equation}
\end{lemma}
\begin{proof}
The coefficients $d_j=[X^j]C_b(X)^\ell$ are log-concave with interval
support. Indeed this holds for a single factor. The Toeplitz matrix
$(d_{j-i})$ of such a sequence has nonnegative minors of order two by
comparison of adjacent ratios. Cauchy--Binet preserves this under
matrix products, which correspond to convolution. The sums are finite.

For large $\ell$ we have $\ell<r<b\ell$. For
$d_{r-1}/d_r\le z\le d_r/d_{r+1}$ the term $d_r z^r$ is maximal. Thus
\[
 \frac1{b\ell+1}\inf_{v>0} C_b(v)^\ell v^{-r}
 \le D\le\inf_{v>0} C_b(v)^\ell v^{-r}.
\]
The minimizer has tilted mean $r/\ell$ and therefore tends to $x$.
Taking logarithms gives \eqref{eq:dimension}.
\end{proof}

For the $K$ layers in one sender region take the product of the
selected label families. All legs know the sender label, with $P^K$
choices, so it gives a direct sum. For each choice the two receivers
share a finer label with $M=Q^K$ values, one per assignment of blocks.
The sender cannot yet condition its map on this finer label.
Lemma~\ref{lem:labels} supplies a local copy. Only then do we split
each union into the two sets specified by that assignment. The split
is unique, and each receiver has $D^K$ possible sets, since it must
meet each of its $\ell$ blocks in every layer.

Use the Fourier degeneration independently in the three cyclic
regions, taking $(5M)^3$ copies in direct sum. The three exponents
after Fourier summation are squares, so each must vanish in the
constant term. This gives $(P^K M)^3$ direct summands, each with
a pairing of length $M D^{2K}$ per unordered pair. The factor $M$ is
the new receiver pairing, and the other two factors come from the
two directions of the pair. Thus with $Y_*=\mathcal Q_{n,r}^{\bs K}$,
\begin{equation}\label{eq:blockbound}
 \spm(Y_*)\ge\frac{(P^K M)^3}{(5M)^3}\spm(\MM_{MD^{2K}})
 \ge\frac{P^{3K}(Q^KD^{2K})^{9/4}}{125}.
\end{equation}
The loss is independent of $K$.

\begin{lemma}\label{lem:round}
Proposition~\ref{prop:active} holds also for $b\ge3$.
\end{lemma}
\begin{proof}
Take $p=100s$, $\ell=\kappa p/2$, $K=2s-2$ for integers $s\ge2$.
Then $r=\fl{75\gamma bs}$ satisfies $4r\le n=pb$. By
\eqref{eq:vacant}, \eqref{eq:dimension} and \eqref{eq:blockbound},
dividing the logarithm of the last lower bound by $N_*$ gives a
limit inferior at least
\[
 \frac{3h(\kappa)+(9/4)(h(\kappa/2)-h(\kappa)
       +\kappa(\log C_b(x)-\mu\log x))}{3b}=\Lcal_b(\gamma).
\]
Here $\log v_A=p h(\kappa)+o(p)$ and $\log v_B=p h(\kappa/2)+o(p)$.
Choose the largest $s$ with $J_*=4sr\le J$. Since $J_*/s^2\to300\gamma b$
and successive values differ by $O(s)$, we have $J-J_*=o(J)$.
For each missing unit add a disjoint two-point set per pair,
using $(1,-1)$ at both ends and halving one end to normalize the
pairing. This preserves the simultaneous vanishing and gives
$n_1=N_*+6(J-J_*)=2J/\gamma+o(J)$. At $\gamma=1/3$ we have
$4r=n$ exactly, so \eqref{eq:bidir} gives $n_1=6J$.
\end{proof}

\section{Retaining a constant fraction of the diagonal}\label{sec:diagonal}

The active part uses $2J$ units of degree in each leg. To compare
with the original dimension we need nearly the whole binomial coefficient
from the unused points. A polynomial loss here could exceed the gain
from the active part.

\begin{lemma}\label{lem:common}
If $20r\le7n$, then $F_0^{n,r}$ degenerates to a diagonal of length
at least $\binom nr/25$. This includes $n=r=0$.
\end{lemma}
\begin{proof}
For $r=0$ the tensor is scalar. Otherwise $n\ge3$. Order all $r$-sets
by element sum, breaking ties arbitrarily. Scan their coordinate
functionals on $H_{n,r}$ in this order, retaining one if it is independent
of all preceding ones. Scan again in reverse. Each scan retains
$d(n,r)$ pivots. In the first scan every set containing $n$ is discarded.
Indeed, deleting $n$ gives a completion equation expressing this
coordinate in terms of strictly earlier ones. In the reverse scan
the same holds for sets containing $1$. The two discarded sets of
coordinates therefore overlap in at least $\binom{n-2}{r-2}$ places.

With $p=r/(n+1)\le7/20$, inclusion-exclusion gives the following
lower bound for the fraction of common pivots.
\begin{equation}\label{eq:pivots}
 1-2\frac{p}{1-p}+\frac{r(r-1)}{n(n-1)}
 \ \ge\ \frac{13}{20}+p+p^2-\frac{2p}{1-p}\ >\ \frac1{25}.
\end{equation}
The last fraction on the left is at least $p^2-p/(n+1)$ and
$p/(n+1)\le7/20-p$. For the strict inequality use
$p^2\ge7p/10-49/400$ and $2p/(1-p)\le40p/13$. The resulting affine
lower bound takes its minimum at $7/20$.

For each common pivot $i$ choose harmonic inputs $a_i,b_i$, normalized
to one there, with $a_i$ zero on earlier coordinates and $b_i$ zero
on later ones. These exist by independence in the respective scans.
Then $F_0(a_i,b_j,a_k)$ vanishes unless $i\le j$ and $k\le j$.
Weight the three inputs by $v^{-i},v^{2j},v^{-k}$, using the same
numbering in all three legs. On a nonzero entry the exponent
$(j-i)+(j-k)$ is nonnegative and vanishes only for $i=j=k$.
Only that pivot contributes, with value one, giving the required diagonal.
\end{proof}

Now put $n=N-n_1$ and $r=t-2J$. Restrict to products of harmonic
inputs on the two parts. Equal local degrees in the three legs force
the three pair counts to agree within each part. Therefore
\begin{equation}\label{eq:split}
 F_j^{N,t}\mapsto\sum_{u+v=j} F_u^{n_1,2J}\bs F_v^{n,r},
\end{equation}
where only admissible indices occur. With the maps from
Proposition~\ref{prop:active}, the image of $T$ is exactly
$c_JY\bs F_0^{n,r}$. Thus if $n_1\le N$ and $20r\le7n$,
\begin{equation}\label{eq:credit}
 \log\spm(T)\ge\log\spm(Y)+\log\binom nr-\log25 .
\end{equation}
In particular, for $n_1=3u$ and $u\ge3J$ the first term can be
taken to be at least $(9/4)\log d(u,J)$ by the three-pair construction.
The same fixed point values both factors after isolation.
No multiplicativity of asymptotic rank on different tensors is required.

\section{A uniform comparison of the two parts}\label{sec:uniform}

Write $a_N=t/N$, $s_N=2J/t$ and $G=\log(\spm(T)/d)$.
The next estimate tracks what we pay to remove the active part.

\begin{lemma}\label{lem:loss}
For $0\le n_1\le N$ and $2r\le n$, with $n,r$ as above,
\begin{equation}\label{eq:loss}
 \log\binom Nt-\log\binom nr
 \le \max\{n_1,2J/a_N\}\,h(a_N)+O(1)
\end{equation}
with an absolute constant.
\end{lemma}
\begin{proof}
For $0\le k\le m/2$, Stirling's formula with bounded remainder gives
\[
 \log\binom mk=m h(k/m)-\tfrac12\log\max(1,k)+O(1),
\]
where the entropy term is zero for $m=k=0$. This follows by retaining
the half-logarithms in the three factorials and using $m-k\ge m/2$.
In the difference on the left of \eqref{eq:loss} the half-logarithms
contribute $\tfrac12\log(\max\{1,r\}/t)\le0$ since $r\le t$ and
$t\ge1$. The two bounded remainders contribute $O(1)$.
For $n>0$ put $c=r/n$. If $c\le a_N$ then
$h(c)\ge(c/a_N)h(a_N)$ by concavity. Otherwise $h(c)\ge h(a_N)$
by monotonicity up to $1/2$. These give the two alternatives in
\eqref{eq:loss}. When $n=0$ the first entry of the maximum is $N$.
\end{proof}

\begin{lemma}\label{lem:sparse}
For $J\ge1$ and $a_N\le1/9$ one has $G\ge L/4-O(J+1)$.
\end{lemma}
\begin{proof}
Set $u=\fl{2J/(3a_N)}$, so $u\ge J/(3a_N)\ge3J$.
Since $3u\le2J/a_N$, the residual density is at most $a_N$
when there are residual points. We may use \eqref{eq:credit}.
Now $\log d(u,J)\ge J\log(1/a_N)-O(J+1)$ by the same Stirling
bound, since $d(u,J)\ge\frac12\binom uJ$ and $h(J/u)\ge(J/u)\log(u/J)$.
In \eqref{eq:loss} the loss is at most $2L+O(J+1)$ since
$h(a)\le a\log(1/a)+a/\ln2$. Subtracting this from
$(9/4)\log d(u,J)$ proves the claim even for bounded $J$.
\end{proof}

\begin{lemma}\label{lem:bulk}
Suppose $a_N\to a>0$, $s_N\to s$ and $J\to\infty$.
Choose a single branch $\Lcal_b$ from \eqref{eq:rate} valid near
$a$ within $(0,1/3]$. Then
\begin{equation}\label{eq:bulk}
 \liminf\frac{G}{J}\ge \frac2a\bigl(\Lcal_b(a)-h(a)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
If $a=1/3$, take $\gamma=1/3$ in Proposition~\ref{prop:active}.
Then $n_1=6J$, so $3(t-2J)\le N-6J$ even for an empty remainder.
Since $6J\le 2J/a_N$, \eqref{eq:credit} and \eqref{eq:loss} give
\eqref{eq:bulk} directly.

For $a<1/3$ first fix $\gamma>a$ sufficiently close to $a$.
Eventually $n_1=2J/\gamma+o(J)\le2J/a_N\le N$, so the residual
density is at most $a_N$ when any points remain. By
\eqref{eq:credit} and \eqref{eq:loss} we get
\[
 \liminf G/J\ \ge\ (2/\gamma)\Lcal_b(\gamma)-(2/a)\,h(a).
\]
Let $\gamma$ decrease to $a$. This order of limits absorbs the rounding error.

\smallskip\noindent
\textit{Precision when $s=0$.}\label{lem:small}
Here $n/N\to1$ and $r/t\to1$. The half-logarithmic difference
$\tfrac12\log(r/t)$ tends to zero, so the total Stirling correction
is bounded even in absolute value. No loss of order $\log N$ has been
absorbed into $o(J)$.

\smallskip\noindent
\textit{When $s>0$.} We use only the upper bound in \eqref{eq:loss}. At $r=0$
the half-logarithmic difference is $-\tfrac12\log t$, which can be
unbounded in magnitude and still helps the upper bound.
\end{proof}

\section{The numerical margin}\label{sec:num}

\begin{lemma}\label{lem:rates}
For every $0<a\le1/3$ there is a branch in Table~\ref{tab:certificate}
with
\begin{equation}\label{eq:margin}
 \Lcal_b(a)>h(a)+\frac{5a}{144}\log(1/a).
\end{equation}

\end{lemma}
\begin{proof}
Work in natural units, putting $H=h\ln2$. For $b>0$ the variance of
the tilted size in \eqref{eq:tilt} is
\[
 \sigma^2=\mu+(b-1)\frac{x}{1+x}\mu-\mu^2
       \le \mu(1-\mu/b).
\]
This follows by differentiating the mean with respect to $\ln x$
and using $\mu\ge bx/(1+x)$. At the optimizing $x$ the terms involving
$x'$ cancel in the first derivative of $\Lcal_b(a)\ln2$, giving
$-(9/8)\ln x$. Thus
\[
 -(\Lcal_b\ln2)''=\frac{27b}{16\kappa\sigma^2}
 \ \ge\ \frac{9/8}{a(1-3a/(2\kappa))}
 \ >\ \frac{1}{a(1-a)}+\frac{5}{144a}.
\]
For $b=0$ direct differentiation gives the middle expression with
$\kappa=1$. The strict inequality uses $\kappa\le1$ and $9/8>1+5/144$.
The right side is the negative second derivative of
$H(a)+(5a/144)\ln(1/a)$. The difference in \eqref{eq:margin} is
therefore strictly concave on each interval. At zero its limit is zero.
The same tilted mean is available at $1/3$ by \eqref{eq:tilt}.

\begin{table}[htb]
\centering
\caption{Choice of branch. Entries $l,r$ are exact endpoints. Each
nonzero endpoint is checked for the branch in its own row, including
both choices at a shared endpoint.}\label{tab:certificate}
\begin{tabular}{rrr@{\qquad\qquad}rrr}
\toprule
$l$ & $r$ & $b$ & $l$ & $r$ & $b$\\ \midrule
$0$ & $.001$ & $0$ & $.118$ & $.170$ & $8$\\
$.001$ & $.007$ & $785$ & $.170$ & $.218$ & $6$\\
$.007$ & $.026$ & $118$ & $.218$ & $.247$ & $5$\\
$.026$ & $.063$ & $34$ & $.247$ & $.300$ & $4$\\
$.063$ & $.118$ & $15$ & $.300$ & $1/3$ & $3$\\
\bottomrule
\end{tabular}
\end{table}

Here are reproducible rational checks for the endpoints. At each
positive end of a row with $b>0$, bisect $[0,1]$ forty times by comparing
$bx(1+x)^{b-1}$ with $\mu C_b(x)$. For the resulting bracket $[l',r']$
use $\ln C_b(l')+\mu\ln(1/r')$ as a lower bound for
$\ln C_b(x)-\mu\ln x$. Move the target to the left, expressing
$-H(a)$ as $a\ln a+(1-a)\ln(1-a)$ and the last correction as
$(5a/144)\ln a$. For $b=0$ expand the positive entropy using logarithms
of reciprocals. Thus all logarithms have nonnegative multipliers.

For each argument $y>0$ write $y=2^k m$ with $1\le m<2$ and round
$(m-1)/(m+1)$ down to a multiple $z$ of $10^{-9}$. Use
\[
 \ln y\ge k\ln2+2\sum_{i=0}^{5}\frac{z^{2i+1}}{2i+1}.
\]
For $\ln2$ use $0.693147180$ below and $0.693147181$ above, according
to the sign of $k$. These bounds follow from the same series at $1/3$
through $i=10$, with remaining tail at most
$2z^{23}/(23(1-z^2))$ there. The resulting rational differences
exceed $0.0000635$ at all nineteen positive ends, in natural
units. Use the last row with $\kappa=49/50$ and expand both positive
entropy terms in \eqref{eq:rate} using logarithms of reciprocals.
The witnesses in \code{StrongTable.lean} use
\code{NumBounds.lean}. The rational margins are checked in
\code{EndpointMargins.lean}. Concavity gives the
result, including strict positivity inside the first interval.
\end{proof}

\section{One constant for all sizes}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:flag} gives the flattening ranks and Lemma~\ref{lem:upper} the upper bounds.
For each unit of $J$ use one disjoint two-point set per pair,
with $(1,-1)$ at both ends. This gives a nonzero scalar at the last
index and kills all lower terms. These $6J$ points leave residual
density at most $1/3$. Thus \eqref{eq:credit} and \eqref{eq:loss}
give $G\ge -(2J/a_N)h(a_N)-O(1)$, also for $J=0$ with an empty
first part. In particular $G$ is bounded below whenever $L$ is bounded,
since $h(a)/a\le\log(1/a)+1/\ln2$.

Suppose $5L/72-G$ is unbounded above. Choose a sequence on which it
tends to infinity, allowing even $\spm$ to vary. Then $L\to\infty$.
Extract a subsequence with $a_N\to a\in[0,1/3]$ and $s_N\to s\in[0,1]$.
If $a=0$, Lemma~\ref{lem:sparse} contradicts the choice since
$J/L\to0$. Otherwise $J\to\infty$, and Lemmas~\ref{lem:bulk}
and~\ref{lem:rates} give
\[
 \liminf G/J\ge (2/a)(\Lcal_b(a)-h(a))>(5/72)\log(1/a).
\]
This contradicts $L/J\to\log(1/a)$. All bounds were uniform in the
point, using only \eqref{eq:pairs} for its matrix multiplication values.
Finally $\spm(T)\le\arank(T)$ by duality.
\end{proof}

\begin{corollary}\label{cor:mixed}
For any $s$ forms $T_i$ as in Theorem~\ref{thm:main} with dimensions
$d_i$ and parameters $L_i$, and $q\ge1$,
\[
 \arank\bigl(\MM_q\bs T_1\bs\cdots\bs T_s\bigr)
 \ \ge\ q^{9/4}\left(\prod_i d_i\right)
 2^{(5/72)\sum_i L_i-Cs}.
\]
\end{corollary}
\begin{proof}
Evaluate the product at a single point satisfying \eqref{eq:pairs}
and use its multiplicativity and \eqref{eq:main}.
\end{proof}

\begin{corollary}\label{cor:bounded}
For any sequence in Theorem~\ref{thm:main}, boundedness of any one of
$\arank(T)/d$, $R(T)/d$, $\srank(T)/d$ is equivalent to boundedness
of $L$. Each ratio tends to infinity exactly when $L$ does.
\end{corollary}
\begin{proof}
Apply \eqref{eq:main} in both directions. The same argument applies
to any quantity between the point value and symmetric rank, after
division by $d$.
\end{proof}

For instance, take $N=6m$ and $T=F_1$ throughout. For $t=2m$
we have $L=\log3$, while for $t=2$ we have $L=\log(3m)$.
The three ratios stay bounded in the first sequence and tend to
infinity in the second.

\begin{corollary}\label{cor:slow}
For every $0<a\le1/3$ and every sequence $B_N\to\infty$, there
are pure terms $F_J$ with $t=\fl{aN}$ and $J=o(N)$ for all sufficiently
large $N$ such that all three ratios tend to infinity and are eventually
at most $B_N$.
\end{corollary}
\begin{proof}
We may take $B_N>2$ after discarding a finite initial segment.
Set $t=\fl{aN}$ and for all sufficiently large $N$ choose
\[
 J=\min\left\{\fl{\sqrt N},
   \fl{\frac{\log B_N-1}{\log(N/t)}}\right\}.
\]
The denominator tends to $\log(1/a)>0$, so $J\to\infty$. Since
$J\le\sqrt N$, we have $J=o(N)$ and eventually $2J\le t$. For
$T=F_J$ the ratios then diverge by Corollary~\ref{cor:bounded},
and the upper bound in \eqref{eq:main} makes them all at most $B_N$.
\end{proof}

\section{The sharp exponent at the last layer}\label{sec:corner}

\begin{theorem}\label{thm:sharp}
Let $N=6J$ and $t=2J$ with $J\ge1$. For every $T$ with $c_J\ne0$,
\[
 6J-O(\sqrt{J\log(J+1)})\le\log\arank(T)
 \le\log R(T)\le\log\srank(T)\le6J .
\]
For $F_0$ all three logarithms are $6J h(1/3)+O(\log(J+1))$.
\end{theorem}

Choose $R_1$ and $R_2$ independently from
$\arank,R,\srank$. Subtracting the two logarithmic estimates gives
\begin{equation}\label{eq:gap}
 \lim_{J\to\infty}\frac1{6J}\log
 \frac{R_1(F_J^{6J,2J})}{R_2(F_0^{6J,2J})}=1-h(1/3)>0 .
\end{equation}
The lower bound at the last layer uses the point $\spt$
from \eqref{eq:liu} and is independent of \eqref{eq:pairs}.
First we explain which coefficients the two
restrictions used in its proof can access.

\subsection{Two operators and the shortest uniform length}

Set $A=q^2+4$. We allow the two letters $Mf=qf$ and
$\mathcal D f=A f'$, with words acting by composition.
Let $V_k$ be the even polynomials in $q$ of degree at most $k$ and
write $[A^j]$ for the coefficient functional in the basis of powers of $A$.

\begin{theorem}\label{thm:words}
Let $k=2m$ and $\Lambda\in V_{2k}^*$. Put $\lambda_i=\Lambda(A^i)$.
The restrictions to $V_k$ of the functionals $\Lambda W$ for words
of length exactly $k$ span
\[
 \operatorname{span}\{[A^j]:0\le j\le m,\
       (\lambda_j,\ldots,\lambda_{j+m})\ne0\}.
\]
If $\Lambda(1)\ne0$, their span contains $f\mapsto f(2\mathrm i)$.
For these two letters $k$ is optimal in the worst case. For some
$\Lambda$ fixed in advance on $\C[q]$ with $\Lambda(1)=1$, no combination
of shorter words of either parity recovers this evaluation.
\end{theorem}
\begin{proof}
Write the current polynomial as $q^\epsilon f(A)$ and set
$\theta=A\partial_A$. On an even input $f$, the letters $M,\mathcal D$
give $qf,2q\theta f$. On an odd input $qf$ they give
$(A-4)f,Af+2(A-4)\theta f$. Thus a word of length $k$ sends $A^j$
into the span of $A^j,\ldots,A^{j+m}$, giving one inclusion.

For the reverse, suppose $f(A)$ has lowest and highest nonzero powers
$v,z$. Let $l$ letters remain, $\epsilon=l\bmod 2$ and
$z-v\le\fl{l/2}$. We claim that the outputs from $q^\epsilon f(A)$
span every $A^j$ for
\[
 v\le j\le z+\lceil l/2\rceil.
\]
The claim at $l=0$ concerns just one monomial. For even $l=2a>0$
and $v<z$, apply $\mathcal D-2zM$ and $\mathcal D-2vM$ separately.
After removing the common factor $q$, the first output retains its
lowest power $v$ and loses the highest one. The second retains $z$
and loses the lowest one. Both widths are at most $a-1$.
Induction gives intervals containing $[v,v+a]$ and $[z,z+a]$.
They meet since $z-v\le a$. For $v=z$, apply $M$ and use induction
directly.

For odd $l=2a+1$, use $\mathcal D-(2z+1)M$ and $\mathcal D-2vM$.
The first output is supported in $[v,z]$ with nonzero term at $v$.
The second is supported in $[v+1,z+1]$ with nonzero term at $z+1$.
Indeed the coefficients multiplying $A^i$ and $A^{i+1}$ under
$\mathcal D-cM$ on $qA^i$ are $-4(2i-c)$ and $2i+1-c$.
Induction now gives $[v,v+a]$ and $[z+1,z+1+a]$, leaving no gap.

Apply the claim with $l=k$ to $0\ne f\in V_k$. All $\Lambda W$ kill
$f$ exactly when $\lambda_v,\ldots,\lambda_{z+m}$ vanish.
The intervals $[j,j+m]$ for occupied $j$ cover $[v,z+m]$, since
$z-v\le m$. Thus the two spaces of functionals have identical common
kernels, proving equality by finite-dimensional duality.

The constant term in $A$ is $f(2\mathrm i)$. To see optimality for
$k>0$, take $\Lambda$ to be evaluation at zero on all polynomials
and $f=q^k$. Each letter lowers the vanishing order at zero by at
most one. Any shorter word gives zero there, whereas $f(2\mathrm i)\ne0$.
\end{proof}

\subsection{From unrestricted partitions to harmonic mixtures}

\begin{lemma}\label{lem:corner}
With the single point $\spt$ in \eqref{eq:liu}, every $T$ in
\eqref{eq:T} with $3t\le N$ and $J\ge1$ satisfies
\[
 \log\spt(T)\ge 6J-O\bigl(\sqrt{J\log(J+1)}\bigr).
\]
\end{lemma}
\begin{proof}
We first transfer the partition estimate to harmonic inputs. Then
we show how to match the leading coefficients of that harmonic
partition tensor by a restriction of an arbitrary mixture.

\paragraph{Finding a large harmonic component.}
For $n>0$ and $u_1+u_2+u_3=s\le n$ let $Q$ sum the disjoint triples of sets of
sizes $u_i$ on the corresponding harmonic spaces. We claim
\begin{equation}\label{eq:unequal}
 R(Q)\le \sum_{j\le s/2}\binom nj \le 2^{n h(s/(2n))}.
\end{equation}
In $G_j$ use the three respective degrees. Each triple of sets with
union of size $r$ contributes its input monomial times
$v^r(1+v)^{n-r}$ to $\sum_j G_jv^j$, by summing over supersets.
Divide by $(1+v)^{n-s}$ before evaluating at $v=-1$. The terms with
$r<s$ vanish, and those with $r=s$ give $(-1)^sQ$.

Now compute the same quotient by the centered Bernoulli argument of
\eqref{eq:Bernoulli}. Let $E_z$ sum over triples with no singletons
and exactly $z$ triple points. The pair counts are
$(u_i+u_j-u_k-z)/2$ for distinct $i,j,k$, so only nonnegative
integer counts are allowed. The identity becomes
\[
 \sum_j G_j v^j=(1+v)^{n-s}\sum_z E_z v^{(s-z)/2}(1-v)^z.
\]
The lowest powers on the right are distinct and at most $s/2$.
Triangular elimination expresses $Q$ in the span of the $G_j$ for
$j\le s/2$. Each subset gives one product of three linear forms,
proving the first inequality of \eqref{eq:unequal}.
For the second use the binomial distribution with parameter
$p=s/(2n)\le1/2$. For $j\le np$ the weight $p^j(1-p)^{n-j}$ is at least
$2^{-nh(p)}$, with the case $p=0$ immediate.

For $n=3m$ split off $\ker D$ repeatedly to obtain
\[
 M_{n,m}=\bigoplus_{d=0}^m U^dH_{n,m-d}.
\]
Projections on the three legs extend each of the $(m+1)^3$ components
of $B_m$ by zero. Restriction recovers it, so its value is unchanged.
By subadditivity some component has value at least $\spt(B_m)/(m+1)^3$,
adding $3\log(m+1)$ to the loss in \eqref{eq:liu}. Thus for some $d_1,d_2,d_3$
\[
 C(x_1,x_2,x_3)=B_m(U^{d_1}x_1,U^{d_2}x_2,U^{d_3}x_3),
 \qquad \log\spt(C)\ge3m-9\log(m+1).
\]
Writing $D_0=\sum d_i$ and $u_i=m-d_i$, one has $C=D_0!\,Q$.
Each raising step uses a free point, with $D_0$ choices down to one.
Here $s=3m-D_0$, so $s/(2n)=1/2-D_0/(6m)$.
By \eqref{eq:unequal} and $1-h(1/2-v)\ge2v^2/\ln2$, obtained by
integrating the second derivative, $D_0\le\sqrt{54m\ln(m+1)}$.

\paragraph{Restoring the missing degrees.}
Let $W_b$ be $B_b$ restricted to $H_{3b,b}^3$. To see that it is nonzero,
put $(1,1,-2)$ in every leg on each of $b$ triples and take products.
The value is $(-12)^b$. Write $b=m+l$ with $l\ge\max_i d_i$.
For each $d=d_i$, $u=m-d$, attach $y\in H_{3l,l}$ to $x\in H_{n,u}$ by
\begin{equation}\label{eq:lift}
 \sum_{j=0}^{d} a_j U^{d-j}x\otimes U^j y,\qquad
 a_0=1,\quad
 \frac{a_{j+1}}{a_j}=-\frac{(d-j)(n-2u-d+j+1)}{(j+1)(l-j)} .
\end{equation}
Lemma~\ref{lem:commute} shows as in \eqref{eq:correction} that this is
harmonic. In a partition, the auxiliary region cannot contain
$3l+\sum j_i$ selected points unless every $j_i=0$. Hence
$C\bs W_l\preceq W_b$. Taking $l=\lceil8\sqrt{b\log(b+1)}\rceil$
for all sufficiently large $b$ ensures $l<b$ and $l\ge D_0$.
Set $e(b)=3b-\log\spt(W_b)\ge0$ by \eqref{eq:unequal}. Then
\[
 e(b)\le9\log(m+1)+e(l),\qquad e(b)=O(\log(b+1)).
\]
Indeed $\log(l+1)\le(3/4)\log(b+1)$ eventually, so induction works
with any sufficiently large constant at least $36$ covering the
finite initial range. Keeping $W_l$ and using the same $\spt$ throughout
is what gives this logarithmic loss.

\paragraph{Two operations with the same last two maps.}
For $t\ge1$ set $P_t(q)=\sum_j q^{t-2j}F_j^{3t,t}$. Its local moments on the
constant, singletons, pairs and triple are $1,0,1,q$ respectively.
In \eqref{eq:Bernoulli} set $N=3t$ and $u=-1$, then multiply by
$(-1)^{3t}$ to recover $W_t$. The coefficient of $F_j$ is
$(-1)^{3t+t+j}2^{t-2j}=(-1)^j2^{t-2j}=\mathrm i^{3t}(2\mathrm i)^{t-2j}$,
where $\mathrm i^2=-1$. Thus $W_t=\mathrm i^{3t}P_t(2\mathrm i)$.
To match the top flag coefficients of $P_t(2\mathrm i)$,
we combine restrictions by varying only the first-leg map.

Let $M$ multiply by $q$ and $\mathcal D=(q^2+4)\partial_q$.
There are restrictions of $P_{t+1}$ to $MP_t$ and $\mathcal D P_t$
with the last two maps identical.

Indeed, on the three new points attach $(1,-1,0)$ to each of the last
two legs. On the first leg the map $x\mapsto x\otimes(1,0,-1)$
produces $q P_t$. A second harmonic map is
\[
 x\mapsto x\otimes(1,1,0)-(2/t)Ux\otimes e_\varnothing ,
\]
since the completion operator $D$ satisfies $DUx=tx$.
This map produces $2qP_t-(4/t)K_t$, where $K_t$ uses
$Ux$ on the old points in the first leg with the same local moments.
To compute $K_t$, replace the unselected basis vector $e_0$ in that
leg by $e_0+v e_1$ at every old point. The linear term adds one
previously unselected point to the first leg. At each $(t+1)$-set $S$
it gives $\sum_{i\in S}x_{S\setminus\{i\}}=(Ux)_S$.
The new singleton means are $0,v,v$. Centering gives pair
moments $1,1,1+qv-v^2$ and triple moment $q-2v$. Thus
\begin{equation}\label{eq:operator}
 K_t=[v]\sum_j(1+qv-v^2)^j(q-2v)^{t-2j}F_j^{3t,t}
     =\tfrac12(tqP_t-\mathcal D P_t).
\end{equation}
Scaling the second choice of first-leg map by $t/2$ gives $\mathcal D P_t$.
The maps are independent of $q$, so each word of length $k$ in
$M,\mathcal D$ acts by restriction from $P_{t+k}$. To combine such words
linearly, combine only their first-leg maps.

\paragraph{Recovering the highest coefficients.}
Suppose $N=3b$, $t=b$ even and $J=b/2$. Define
$\Lambda(q^{b-2j})=c_j$, so $T=\Lambda(P_b)$ and $\Lambda(1)\ne0$.
For positive even $k$ with $2k\le b$ put $t'=b-k$.
Apply Theorem~\ref{thm:words} to the restriction of $\Lambda$ to $V_{2k}$.
We obtain a linear combination $L_0$ of words of length $k$ with
\[
 \Lambda(L_0 f)=f(2\mathrm i)\qquad(f\in V_k).
\]
They restrict from degree $b$ to $t'=b-k$ using the same last two maps.
The maps are independent of $q$, so applying $\Lambda$ commutes
with the restriction. Every word sends polynomials of degree at most
$t'$ to polynomials of degree at most $b$. Consequently
$S=\Lambda(L_0 P_{t'})\preceq T$ agrees with $P_{t'}(2\mathrm i)$
at every index with $t'-2j\le k$.
Writing $n'=3t'$, the remaining terms have $t'+j<(n'-k)/2$.
Triangular elimination and the binomial estimate in \eqref{eq:unequal} give
\[
 R(P_{t'}(2\mathrm i)-S)\le
 2^{n'h(1/2-k/(2n'))}\le 2^{n'-k^2/(2n'\ln2)}
\]
when $k<n'$. Take $k$ to be the smallest even integer at least
$A_0\sqrt{N\log(N+1)}$ with $A_0$ fixed. Since $n'\le N$ and $e(t')=O(\log(N+1))$, we can choose
$A_0$ large enough that $k^2/(2n'\ln2)\ge e(t')+1$ eventually.
Also $k<n'$ and $2k<b$ eventually. Thus the error
$E=P_{t'}(2\mathrm i)-S$ has rank at most $\spt(W_{t'})/2$.
The scalar $\mathrm i^{3t'}$ preserves the value, so subadditivity gives
$\spt(S)\ge\spt(W_{t'})-R(E)$. Hence
$\spt(T)\ge\spt(S)\ge\spt(W_{t'})/2$, and
$\log\spt(T)\ge N-O(\sqrt{N\log(N+1)})$.

Finally split off $6J$ points of degree $2J$ by \eqref{eq:split}.
On the remainder use the same harmonic inputs in all legs, one
$(1,1,-2)$ per triple for $t-2J$ triples. They fit since $N\ge3t$,
and their diagonal evaluation is nonzero. Thus the coefficient at
$J$ remains nonzero on the first part. Apply the even case there
with $b=2J$. For the finitely many small $J$ increase the implied
constant, using $\spt(T)\ge1$ for nonzero $T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Lemma~\ref{lem:corner} gives the lower bound. The cube expansion
gives the upper bound $\sum_{i=0}^J\binom{6J}{2J+i}\le 2^{6J}$.
For $F_0$, flattening and the first cube sum sandwich the three
ranks between $\tfrac12\binom{6J}{2J}$ and $\binom{6J}{2J}$.
Stirling's formula completes the proof.
\end{proof}

\section{Beyond the stable range}\label{sec:extended}

\subsection{Which coordinates remain independent?}

For $2t\le N$ set
\[
 e=\max\{0,\lceil(3t-N)/2\rceil\},\qquad
 D_*=\fl{t/2}-e,\qquad
 P_{N,t}(q)=\sum_j q^{t-2j} F_j^{N,t}.
\]

\begin{proposition}\label{prop:reduced}
The forms $F_0,\ldots,F_{D_*}$ form a basis of all invariant trilinear
forms. If $D_*<0$ the space is zero. The linear relations among the
full list of coefficients are given by
\begin{equation}\label{eq:divisible}
 (q^2+4)^e\mid P_{N,t}(q).
\end{equation}
\end{proposition}
\begin{proof}
The full list spans by Section~\ref{sec:flag}. The triangular change of
basis there remains valid at the origin by clearing the denominator
in \eqref{eq:Bernoulli}. Thus $G_{t+j}$ for $0\le j\le\fl{t/2}$
also span. Translation invariance of $P_x$ gives
$\ell_{S^c}(x)=P_x(\mathbf1-\mathbf1_S)=(-1)^t\ell_S(x)$, so
\[
 G_{N-s}=(-1)^tG_s .
\]
Terms with $s<t$ vanish. For $2s=N$ and $t$ odd the middle term
also vanishes. Hence only the indices $s=t+J$ satisfying
\eqref{eq:admissible} below are needed. This gives dimension at most
$\max(0,D_*+1)$, including the empty flag. Indeed $J\le D_*$ is equivalent to
\begin{equation}\label{eq:admissible}
 2J\le t,\quad 2t+2J\le N,\quad
 2t+2J=N\ \Longrightarrow\ t\ \text{even}.
\end{equation}
In fact $2\fl{t/2}=t-(t\bmod 2)$.

For $2s\le m$ we can make $F_0^{m,s}$ nonzero unless $2s=m$ and
$s$ is odd, when the invariant space is zero. Use one four-point
block per two units of degree and one triple for an odd unit.
On a quartet put $x_{14}=x_{23}=-2$ and $x_{ij}=1$ on the other four
pairs. The row sums vanish and $\sum x_{ij}^3=-12$ over unordered
pairs. On a triple use $(1,1,-2)$. Take products, also allowing an
empty product. Now reserve $6J$ points for the two-point pairings of
Proposition~\ref{prop:flag}. On the remainder $(m,s)=(N-6J,t-2J)$
the diagonal test works by \eqref{eq:admissible}. Thus any proposed
relation with last index $J\le D_*$ gives a nonzero evaluation.
This proves equality in the dimension bound, in agreement with
\cite[Corollary~5]{Rosas} at $x=e$ and $y=\lceil(t+1)/2\rceil$.

To describe all relations, assume $D_*\ge0$, as otherwise every
coefficient is zero. Direct evaluation on the quartet above gives
$F_1=-48$ and hence $P_{4,2}(q)=-12(q^2+4)$. Use $e$ such quartets.
The remaining parameters $n=N-4e$, $r=t-2e$ satisfy $n\ge3r\ge0$.
The convolution \eqref{eq:split}, valid for arbitrary splits of
the degree, identifies the restricted polynomial with
\[
 (-12)^e(q^2+4)^e P_{n,r}(q).
\]
Restriction to these tests is injective on the invariant space.
Indeed the first $D_*+1$ coefficients in descending degree restrict
to an invertible triangular combination of the stable basis on the
remaining points. A linear functional on polynomials of the required
degree and parity therefore annihilates $P_{N,t}$ exactly when it
annihilates all $(q^2+4)^e q^{r-2i}$, $0\le i\le D_*$.
By duality the scalar evaluations of $P_{N,t}$ span precisely the
space of these multiples, proving \eqref{eq:divisible} and completeness
of the resulting relations.
\end{proof}

For example, $N=100$, $t=34$ gives $e=1$ and $D_*=16$.
Evaluation at $2\mathrm i$ eliminates
$F_{17}=-\sum_{j=0}^{16}(-4)^{17-j}F_j$.
In the rest of Section~\ref{sec:extended}, $J$ denotes the last nonzero
index \emph{after} this elimination.

\subsection{A larger range for the residual diagonal}

\begin{lemma}\label{lem:wider}
For $9r\le4n$ the diagonal $F_0^{n,r}$ degenerates to a diagonal of
length at least $2^{-1800}\binom nr$.
\end{lemma}
\begin{proof}
If $n<1800$ use the nonzero test above and retain a single entry.
If $20r\le7n$ use Lemma~\ref{lem:common}. Otherwise put $m=n-20$,
so $11\le r$ and $20r\le9m$. Set aside two disjoint reserves of ten
points each. On the central $m$ points take the space
$W=\ker(D^{11}:M_{m,r}\to M_{m,r-11})$. Its codimension is at most
\[
 \binom m{r-11}\le (9/11)^{11}\binom mr < \tfrac14\binom mr .
\]
The forward and reverse pivot scans on $W$ therefore have at least
half the coordinates in common.

Lift $W$ to harmonic inputs by \eqref{eq:correction} with $s=10$ and
the empty-set vector on a reserve. Use one reserve for legs one and
three and the other for leg two, leaving the unused reserve empty.
On the diagonal a point must occur in all three inputs, so only the
uncorrected terms contribute. We can now use exactly the triangular
degeneration in Lemma~\ref{lem:common} on the central coordinates.
Finally $\binom mr\ge 2^{-20}\binom nr$ since each deletion retains
at least half the sets.
\end{proof}

\subsection{Uniform separation with the reduced index}

\begin{theorem}\label{thm:extended}
For $1\le t\le17N/50$ and any nonzero invariant trilinear form,
define $J$ using
Proposition~\ref{prop:reduced} and $L=J\log(N/t)$. Then for an
absolute $C'$,
\[
 \frac L{17}-C'
 \le\log\frac{\arank(T)}d\le\log\frac{R(T)}d
 \le\log\frac{\srank(T)}d\le L+\log(33/16).
\]
All three flattenings have rank $d$. Corollary~\ref{cor:bounded}
holds throughout this range.
\end{theorem}
\begin{proof}
Fix points as in \eqref{eq:pairs} and \eqref{eq:liu}.
The argument for Lemma~\ref{lem:orbit} applies when $2t\le N$.
The triangular comparison in \eqref{eq:Bernoulli} still works at
the origin because $(1+u)^{N-3t}$ has constant term one.
Repeat Lemma~\ref{lem:upper} with
$\binom Nt/d=(N-t+1)/(N-2t+1)\le(1-a)/(1-2a)\le33/16$,
where $a=t/N$. For the lower bound we need only consider
$1/3<a\le17/50$. Put $u=6J/N$, $n=N-6J$, $r=t-2J$.
By \eqref{eq:admissible}, $2r\le n$. Also $L\le J\log3$, so the
flattening bound suffices for bounded $J$.

First suppose $u\le47/50$. Then
\[
 c=\frac rn=\frac13+\frac{a-1/3}{1-u}\le\frac49.
\]
Use the actual simultaneous restriction of Proposition~\ref{prop:active}
at $\gamma=1/3$ on $6J$ points. By Lemma~\ref{lem:rates}, for all
large $J$ its logarithmic value is at least
$6J(h(1/3)+(5/432)\log3)$, with room to absorb the $o(J)$.
Use Lemma~\ref{lem:wider} on the remainder at the same point $\spm$.
Use the lower estimate for $\binom nr$ and the upper estimate
for $\binom Nt$. The half-logarithms contribute
$\tfrac12\log(t/\max\{1,r\})\ge0$. Each error is at most
$2/\ln 2$ bits by the estimate after \eqref{eq:effective-loss}. Thus
\[
 \log\frac{\spm(T)}d\ge
 6J\bigl(h(1/3)+(5/432)\log3\bigr)+nh(c)-Nh(a)-1800-4/\ln 2.
\]
On $[1/3,4/9]$ the function $h(x)+(9/(4\ln2))x^2$ is convex.
As $a=u/3+(1-u)c$,
\[
 h(a)-u h(1/3)-(1-u)h(c)
 \le\frac{9u}{4\ln2}(a-1/3)(c-1/3)
 \le\frac{u}{600\ln2}.
\]
Since $(5/72-1/17)\ln3>6/600$, we obtain the asserted bound.

For $u\ge47/50$ fix the residual inputs to the diagonal test in
Proposition~\ref{prop:reduced}, possible by \eqref{eq:admissible}.
By \eqref{eq:split} the coefficient at $J$ on $6J$ points is $c_J$
times this nonzero test value. Lemma~\ref{lem:corner} now gives
$\log\arank(T)\ge6J-O(\sqrt{J\log(J+1)})$.
The term of index $t$ in $(t+(N-t))^N$ shows
$\log d\le\log\binom Nt\le Nh(a)\le Nh(17/50)$.
The strict inequality
\[
 (47/50)(1-\log3/102)>h(17/50)
\]
follows from the series in Section~\ref{sec:num}, using
$\ln(1/3)$, $\ln(17/50)$ and $\ln(33/50)$ with positive coefficients
after moving the right side to the left. The margin absorbs the
sublinear loss since $L/17\le6J(\log3)/102$.
This proves the lower bound. The two cases may use different points.
The assertion on ratios follows by taking the two bounds together.
\end{proof}

\appendix
\section{An explicit constant at a smaller slope}\label{sec:effective}

\begin{theorem}\label{thm:effective}
For every point and every form in Theorem~\ref{thm:main},
\begin{equation}\label{eq:effective}
 \log\bigl(\spm(T)/d\bigr)\ge L/17-1000 .
\end{equation}
\end{theorem}

Here the constant $1000$ accompanies $1/17$. The constant for $5/72$
remains unspecified. The proof replaces many layers by a single layer
with several orders of its points. This makes all losses explicit.

Use natural logarithms throughout the estimates below. Put $a=t/N$,
$\lambda=\ln(1/a)$, $\mathcal H=h\ln2$,
$B=2\mathcal H(a)/a+\lambda/17$, and $G_*=\ln(\spm(T)/d)$.
For $m\le2J/a$ say a construction on $m$ points admits $w$ if,
after adjoining the residual diagonal, it gives
$\spm(T)\ge \exp(w)\binom{N-m}{t-2J}/(125\cdot25)$. Then
\begin{equation}\label{eq:effective-loss}
 G_*\ge w-(2J/a)\mathcal H(a)-13 .
\end{equation}
Indeed the residual density is at most $a$ when the remainder is
nonempty. In Lemma~\ref{lem:loss} we may take the absolute error for
each binomial to be $2$ in natural units. For $s\ge1$ the Stirling
remainder $\ln(s!)-(s\ln s-s+\tfrac12\ln s)$ lies between $0$ and
$1$ by Stirling's formula with remainder. For $1\le k\le s/2$ the
additional term $\tfrac12\ln(s/(s-k))$ lies between $0$ and $1$.
The case $k=0$ is exact. Now $4+\ln25+\ln125<13$.
We will use $B\le2+35\lambda/17$, $.69<\ln2<.70$ and
\[
 \ln J\le k\ln2+J/2^k-1\qquad(J\ge1,\ k\ge0).
\]

\paragraph{Small indices and small densities.}
The two-point tests on $6J$ points give $w=0$, handling $J=0$.
For $a>1/9$ we have $\lambda\le3\ln2+1/8$ and $B\le27/4$,
so $99B+13<1000\ln2$ and this also handles $J<100$ there.
For $1\le J$ and $a\le1/9$ take $u=\fl{2J/(3a)}$ in the three-pair
construction. For $0<z\le2/3-a$ we have $u\ge zJ/a$ and
\[
 u\mathcal H(J/u)\ge J(\ln(u/J)+1-J/u)
 \ge J\bigl(\lambda+1-a/z-(1/z-1)\bigr)
\]
by $-\ln(1-y)\ge y$ and $\ln(1/z)\le1/z-1$.
Here $u\ge3J$, so
$\ln d(u,J)\ge u\mathcal H(J/u)-\tfrac12\ln J-3$.
Inserting $w=(9/4)\ln d(u,J)$ gives
\[
 G_*\ge J(\lambda/4+9D'/4-2)-(9/8)\ln J-20,\qquad
 D'=1-a/z-(1/z-1).
\]
For $a\le.001$ take $z=33/50$, so $D'\ge2/5$ and
$\lambda\ge9\ln2>6.2$. Substituting the tangent with $k=4$
gives $G_*\ge J\lambda/17-1000\ln2$.
For $J<100$ the same follows with $z=1/2$, $D'\ge-1$, $k=5$.

\begin{lemma}\label{lem:order}
Let $r,\ell\ge1$, $n=2\ell b$, $4r\le n$ and $H\ge1$ with
$4(n+1)\le3^{2H}(n-4r+1)$.
For $J\ge2r+2H$ set $\delta=J-2r-2H$, $m=3(n+4H)+6\delta$,
$M=\binom{2\ell}\ell$ and $D=[X^r]C_b(X)^\ell$. Assume $D>0$.
When $m\le2J/a$ the construction on $m$ points admits
\begin{equation}\label{eq:order}
 w=\tfrac94(\ln M+2\ln D)-3\ln\bigl(4(n+1)^2\bigr).
\end{equation}
\end{lemma}
\begin{proof}
In each sender region reserve $4H$ points. Use only the head and
tail from the proof of Proposition~\ref{prop:bidir}, with $H$ head
triples and $H$ tail points. This gives normalized harmonic inputs
of degrees $(2H,H,H)$. On the $n$ remaining
points, order sets by the sum of distinct powers of two assigned to
the points in a chosen order. Scan for pivots as in
Lemma~\ref{lem:common}, forward on $H_{n,2r}$ for the sender,
backward on $\ker D^{2H+1}$ in degree $r$ for each receiver.
Here the $D$ in the kernel denotes the completion operator.
Use normalized triangular vectors at pivots, and zero elsewhere.
For the receivers apply \eqref{eq:correction} towards the reserve
with $s=4H-2H=2H$. Any positive correction is impossible
in a contributing term. Indeed the sender set equals the disjoint union
of the two receiver sets in this region, and the sender uses exactly
$2H$ reserve points.

Write $\nu$ for the sum of powers of two. Give the three nominal
indices $S,U,V$ weights $-\nu(S),\nu(U),\nu(V)$.
An actual nonzero term uses $S'=U'\sqcup V'$ with
$\nu(S)\le\nu(S')$ and $\nu(U')\le\nu(U)$, $\nu(V')\le\nu(V)$.
Thus the total weight is nonnegative. It vanishes only at the original
indices, by uniqueness of binary expansion. The constant term selects
exactly those disjoint unions for which all three sets are pivots.

Under a uniform permutation a given sender set is a pivot with probability
$d(n,2r)/\binom n{2r}\ge(n-4r+1)/(n+1)$.
Each receiver fails with probability at most
$\binom n{r-2H-1}/\binom nr\le3^{-2H}$ by codimension and $4r\le n$.
By hypothesis each union survives with probability at least $1/(2(n+1))$.
A batch of $2(n+1)$ independent orders misses a given union with
probability at most $1/2$. Taking $2(n+1)$ batches, the union bound
over fewer than $4^{n+1}$ pairs gives a cover with $4(n+1)^2$ orders.

Sum these constant terms using that many copies in direct sum.
The coefficient of each valid union is now its positive coverage count.
Take independent order indices in the three cyclic regions.
Use the two-point tests for $\delta$ extra units and adjoin the
residual diagonal as in \eqref{eq:split}. The active part has no triple
point, so all lower coefficients vanish. Use all $2\ell$ blocks with complementary receiver labels as in
Section~\ref{subsec:assignments}. After the Fourier step, the sender
knows the label, so its union determines the two receiver sets.
It can now divide by their coverage count locally.
As in \eqref{eq:blockbound}, the matrix factor contributes
$(MD^2)^{9/4}/125$, divided by the cube of the cover size.
The diagonal contributes at least $\binom{N-m}{t-2J}/25$,
proving \eqref{eq:order}.
\end{proof}

\clearpage
\begin{lemma}\label{lem:effective-round}
Suppose $J\ge100$, $.001\le a\le1/3$. Choose a positive $b$ from
a row of Table~\ref{tab:certificate} containing $a$, now using
\emph{all} blocks even for $b=3$.
Put $\mu=3ab/2$, $\ell=\fl{r/\mu}$, $n=2\ell b$, where
\[
 \begin{array}{lll}
 b\ge4 & H=11, &r=\fl{J/2}-11,\\
 b=3 & H=5+\fl{\log_2 J}, & r=3\fl{(J-2H)/6}.
 \end{array}
\]
These data satisfy Lemma~\ref{lem:order} with $m\le2J/a$,
$n+1\le1024J$ and $1<r/\ell\le\min(11,b/2)$.
\end{lemma}
\begin{proof}
We have $0\le\delta\le1$ or $0\le\delta\le5$ respectively, and $r\ge39$.
For the second row use $88+2k\le2^k$ for $k=\fl{\log_2 J}\ge7$ by
induction, checking $k=6$ directly. At the table endpoints,
$1<\mu\le33/4$. Thus $\ell\ge1$, $\ell<r$ and
$r/\ell<r\mu/(r-\mu)\le11$.
For $b\ge4$ the right endpoints give $\mu\le39(1-31a/10)$,
so $\ell\mu>r-\mu\ge31ar/10$. Hence $15n\ge62r$ and
$n-4r\ge n/31$. For $b=3$ we have $\ell\ge2r/3$ by
$\mu\le3/2$ and $3\mid r$. Also $n<6J$ and
$3^{2H}\ge3^{10}2^{\fl{\log_2 J}}>24J+4$.
These verify both order conditions and $r/\ell\le b/2$.
Since $\ell<r<b\ell$, the coefficient $D$ is positive.
Finally $n\le4r/(3a)$ implies $n+1\le1024J$ and
$3(n+4H)+6\delta\le2J/a$.
\end{proof}

\begin{lemma}\label{lem:effective-margin}
With these data, $w\ge JB-676$.
\end{lemma}
\begin{proof}
Set $P(v,x)=\ln C_b(x)-v\ln x$ and let $x_*$ have tilted mean $\mu$.
The nine rows with positive $b$ satisfy
\[
 g_b(a):=\frac3{4b}\bigl(\ln2+P(\mu,x_*)\bigr)>
 \mathcal H(a)+a\lambda/34+a/D_b,\qquad
 D_b=\begin{cases}150& b\ge4,\\8000&b=3.\end{cases}
\]
Use the concavity calculation of Section~\ref{sec:num} with
$\kappa=1$ and $1/34$ in place of $5/144$. Subtracting $a/D_b$
leaves concavity unchanged. The same rational checks at the eighteen
ends, recorded in \code{EffectiveTable.lean}, give positive margins.

Let $y=r/\ell$, $z_*=r/\mu$, and let $x$ have tilted mean $y$.
Since $x<1$, $\ln C_b(x)\le bx\le2y\le22$. By minimization in $x$
and $0\le z_*-\ell<1$,
\[
 \frac{4r}a g_b(a)
 \le \frac92 z_*(\ln2+P(\mu,x))
 \le \frac92\ell(\ln2+P(y,x))+104 .
\]
Indeed the last difference is
$\tfrac92(z_*-\ell)(\ln2+\ln C_b(x))$.
The maximal-term argument of Lemma~\ref{lem:dimension} gives
$\ln D\ge\ell P(y,x)-\ln(n+1)$. Also
$\ln M\ge2\ell\ln2-\tfrac12\ln\ell-2$.
Substitution in \eqref{eq:order} yields
\[
 w\ge2r B+4r/D_b-113-12\ln(n+1),
\]
using $104+9/2+6\ln2<113$ and $9/8+9/2+6<12$.
Now $12\ln(n+1)\le84+12\ln J$. We finish by checking
\[
 (J-2r)B+12\ln J\le4r/D_b+479 .
\]
For $b\ge4$, use $B\le33/2$ from $\lambda\le10\ln2$,
$J-2r\le23$, and the tangent with $k=11$.
For $b=3$, use $B\le5$ from $\lambda\le2\ln2$ and
$J-2r\le15+3\ln J$. Here $4r/D_b\ge(J-15-3\ln J)/4000$,
and the tangent with $k=17$ gives
$28\ln J\le28(17\ln2-1)+J/4000$. These give the stated bound.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:effective}]
In the remaining range Lemmas~\ref{lem:effective-round}
and~\ref{lem:effective-margin} together with \eqref{eq:effective-loss}
give $G_*\ge J\lambda/17-689$. Since $689<1000\ln2$, division
by $\ln2$ gives \eqref{eq:effective}.
\end{proof}

\clearpage
\section{One point for all balanced partitions}\label{sec:sites}

We describe the route used in the formalization of \eqref{eq:liu}.
It uses a spectral plane over $\C$. In particular, we give the step
that makes a single point cyclically invariant without assuming symmetry
of the given plane.

\paragraph{Planar prices.}
Write $H(T;p)$ for the price of a nonzero tensor $T$ with its legs
at a tuple $p$ of sites. The zero tensor has spectral value zero at
every placement. We use the spectral placement laws of \cite{Geometry}
and the corresponding formal results in \cite{Books}. On a fixed set
of distinct sites the price of a nonzero tensor is the logarithm of a
normalized spectral point multiplied by the price of a common binary
label. The price of a binary wire is its length. Placing several legs
at the same site groups them together. We use joint convexity of
prices, including convexity along configurations in which every site
moves by the same fraction of its geodesic. A compatible system on the
plane exists by \cite[Theorem~1.1]{Geometry}. Its Lean construction
uses the non-tree wire metric of \cite{Books}.

Prices are invariant under simultaneous translation. Indeed, compare
$p+t$ with the placement of all legs at $t$, whose price is zero.
The cost of moving the legs gives the uniform upper bound
$\sum_i\|p_i\|\log\dim V_i$ for leg spaces $V_i$. A convex function
on a line bounded above is constant.

\paragraph{Reflecting a triangle.}
The grid construction in \cite{Books} gives two isometric copies
$b,c$ of $[-2,2]^2$ in a common price space with price $Q$. The
copies agree on $[-1,1]^2$. Write $d$ for the distance in the
ambient space. For any tuple $X$ in the larger square, any nonzero
tensor $T$ on these sites, $e=(1,0)$ and $p=(1,t)$ with $|t|\le1$, we use
\[
 \begin{aligned}
 Q(T;b\circ X)&=Q(T;c\circ X)=2H(T;X/2),\\
 d\bigl(b(p+re),c(p+se)\bigr)&=r+s\qquad(0\le r,s\le1).
 \end{aligned}
\]
For the first identity, on each finite grid place $T$ on its specified
sites and add one-dimensional legs at the unused sites. The formula
for a single copy in the doubled grid sums three prices. In two
placements the sites are $X/2$, and in the third they all coincide.
Passing to the metric limit preserves the identity by the movement
bound. The second identity is the case of matching outward normals
in the facet comparison for doubled cubes. The corresponding declarations are
\code{Sites.grid\_private}, \code{Sites.limit\_private} and
\code{Sites.chart\_across}.

Take three sites $x_i=(u_i,v_i)$ with $|u_i|\le1/16$, $|v_i|\le1/2$, and
$y_i=(-u_i,v_i)$. Put $X_i(a)=2x_i+(1+a)e$ and
$Y_i(a)=2y_i+(1+a)e$. In the three configurations
\[
 B=b\circ X(1/2),\qquad M=b\circ X(1/4),\qquad D=c\circ Y(1/2)
\]
the three successive distances $B_iM_i,M_iD_i,B_iD_i$ are respectively
$1/4,3/4,1$. Convexity therefore gives
\[
 2H(T;x)=Q(T;M)\le\tfrac34Q(T;B)+\tfrac14Q(T;D)
          =\tfrac32 H(T;x)+\tfrac12H(T;y).
\]
Reflecting twice gives equality. Apply this to the three vertices
$(1/16,0),(-1/16,0),(0,\sqrt3/16)$. The reflection exchanges the
first two vertices. Applying the same argument to prices pulled back
by the rotation cycling these vertices gives another transposition.
The normalized point at this triangle is consequently invariant under
cyclic permutation of the legs.

\newpage
\paragraph{Price of the three-bit tensor.}
For $E$ as in Section~\ref{sec:prices}, let $h(x,y,z)=H(E;x,y,z)$
and write $a=d(x,y)$, $b=d(y,z)$, $c=d(z,x)$, $L=(a+b+c)/2$.
We have $c\le h(x,y,z)\le L$. The wire from $x$ to $z$ is a
restriction. In the other direction $E$ is a degeneration of a common
binary label, whose price is at most the half-perimeter.

We adapt the uncrossing step in \cite[proof of Lemma~3.1, Eq.~(4)]{Liu} to four sites.
\[
 h(x,j,k)+d(i,j)\le h(x,i,j)+h(i,j,k).
\]
Here is the coefficient calculation. On the product of the two copies
of $E$ on the right, apply $|0\rangle\mapsto|0\rangle$,
$|1\rangle\mapsto t|1\rangle$ at $x,k$, for $t\ne0$. On the two
interior legs use the following images of the four basis vectors,
in the order $00,01,10,11$ with the first bit from the first copy.
\[
 \begin{array}{c|cccc}
  i & |0\rangle & t^{-1}|1\rangle & t^{-1}|1\rangle & 0\\
  j & |01\rangle & t^{-1}|00\rangle &
       t|11\rangle-t^{-1}|00\rangle & |10\rangle .
 \end{array}
\]
The output is polynomial with only a constant term and a term of
degree two. In the constant term, the bit at $i$ and the second
bit at $j$ agree. For either value of this bit the remaining tensor
on $x,j,k$ is $E$, except for a minus sign on $001$ when the common
bit is zero. Copy the bit to $k$ and correct the sign there. The price
increase is at most the cost of a common bit at $i,j,k$ less $d(i,j)$,
by the label copying inequality of \cite{Books}. The common bit remains
in the output. Cancelling its price proves the inequality.

Set $u_n=x+n(z-x)$ and $w_n=y+n(z-x)$. Apply the inequality to
$(x,u_n,w_n,u_{n+1})$ and $(x,w_n,u_{n+1},w_{n+1})$. By translation
the first small triangle has price $h(x,y,z)$ and the second has price
at most $L$. Starting with $h(x,x,y)\le a$ gives
\[
 nc-a\le d(x,w_n)\le h(x,u_n,w_n)
 \le a+n\bigl(h(x,y,z)+L-a-b\bigr).
\]
Thus $n(L-h(x,y,z))\le 2a$ for every $n$, proving equality with $L$.
The common binary label has the same price. In particular, at the
fixed triangle the normalized point assigns at least $2$ to $E$.
The three-block argument of Section~\ref{sec:prices} now applies
simultaneously for all $m$.

\clearpage
\section*{Verification and scope}\label{sec:formal}
The Lean project is identified by
\url{https://github.com/ixixi/specht-rank-separation}.
The following names are relative to \code{SpechtRankSeparation}.
The formalization uses natural logarithms internally.

The declaration \code{ArrayDuality.maximum} proves the maximum
formula for arbitrary finite arrays, with direct sum additivity
required of the maximizing point. The module \code{PowerCoordinates}
extends a decomposition on basis tuples to multilinear maps.
Its \code{duality} and \code{limit} give the two formulas for $\arank$
in the definitions used here.

In \code{MatrixCoordinates.rankLE} the third edge is transposed to
obtain the coefficient equations of matrix multiplication.
The \code{OAI.LinearAlgebra.MatrixExponent} modules give the lower bound
of \cite{MM} and the finite rank criterion. The proof in
\code{Paper.matrix\_point} then constructs the required point.
In \code{Paper.separation} one constant works for every eligible point.
The declaration \code{Paper.uniform} uses the same constant for products,
and \code{Paper.uniform\_invariant} includes the effective estimate
for all nonzero invariant forms in the stable range.
The rank criteria and slow divergence are \code{Paper.rank\_scales}
and \code{Paper.slow\_ranks}.

A \code{Point} satisfies monotonicity, the diagonal laws,
subadditivity and multiplicativity. These suffice for \eqref{eq:pairs},
interpolation and domination by asymptotic rank.
The declaration \code{Fourier.finite\_separation} gives the polynomial
family of Lemma~\ref{lem:labels} for arbitrary rectangular arrays.
\code{Point.active} chooses the three maps before the point.
\code{Bidir.blockbound} and \code{Point.credit} retain the
intermediate values in \eqref{eq:blockbound} and \eqref{eq:credit}.

The declaration \code{Paper.partition\_point} supplies one point for
all balanced partitions. It uses the non-tree metric over $\C$ from
\code{SpectralBooks.EveryField}, the reflection argument in
\code{Sites.Square} and the three-block estimate in \code{Sites.Balance}.
Lean derives \eqref{eq:liu} and proves
Lemma~\ref{lem:corner}. This includes the unequal-degree estimate,
the harmonic projections and lifts, and the recursion for $W_b$.
\code{Operator.classification}, \code{Operator.exact\_length} and
\code{Operator.optimal} check Theorem~\ref{thm:words}.
All words of a given length use the same last two maps.

\code{BoundaryWork.relative\_recovery} bounds $R(E)$ from above
and $\spt(S)$ from below by $\spt(W_{t'})/2$. \code{BoundaryWork.input}
packages the bound as \code{BoundaryInput}. The declarations
\code{Paper.endpoint} and \code{Paper.exponential\_gap} use only the
partition point. The declaration \code{Paper.middle} retains the
matrix point value when $1/3\le t/N\le17/50$, $6J/N\le47/50$
and $J$ is sufficiently large.
Both points enter \code{Paper.extension\_invariant}
for arbitrary invariant forms and \code{Paper.extension\_scales}
for the rank criteria.

The identification with the Specht module is \code{TwoRow.specht\_eq}.
The orbit sums and the complement identity give
\code{OrbitFlag.equal\_shape}, which proves \code{Paper.Rosas}.
The declarations \code{Paper.stable\_basis} and \code{Paper.reduced\_basis}
cover all invariant forms. All three flattening ranks
are in \code{Paper.flattening\_ranks}. The declaration \code{Paper.unique\_index}
checks uniqueness of the expansion, and \code{Paper.relations} and \code{Paper.divisible}
give \eqref{eq:divisible} and completeness of the relations.
The constants $C,C'$ remain unspecified. We make no optimality
claim for the coefficients in the separation bounds.

\paragraph{AI assistance.}
ChatGPT provided review material with alternative proofs and checks.
OpenAI Codex was used to examine these arguments, develop proofs,
write and check the Lean formalization, perform numerical checks,
draft and revise the English text, review it and inspect the typeset pages.

\end{document}